\documentclass[11pt,a4paper]{scrartcl}
\usepackage[T1]{fontenc}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype,booktabs,array,enumitem,needspace}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{fancyhdr,caption,xurl}
\definecolor{ink}{HTML}{182F49}
\definecolor{accent}{HTML}{006964}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdftitle={Uniform-Machine Covering has no Multiplicative EPTAS},
  pdfsubject={Parameterized approximation and scheduling on uniformly related machines}]{hyperref}
\usepackage{bookmark}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\FPT}{\mathrm{FPT}}
\newcommand{\Wtwo}{\mathrm{W[2]}}
\newcommand{\size}{\lvert I\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\range}{\operatorname{envy}}
\newcommand{\slow}{\mathcal S}
\newcommand{\fast}{\mathcal F}

\title{Uniform-Machine Covering has no Multiplicative EPTAS}
\author{%
  \begin{tabular}{@{}c@{\qquad}c@{}}
    \href{https://orcid.org/0000-0001-8358-6796}{Klaus Jansen} &
    \href{https://orcid.org/0009-0002-2448-4794}{Björn Schumacher}\\
    \small\ttfamily\href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de} &
    \small\ttfamily\href{mailto:bsch@informatik.uni-kiel.de}{bsch@informatik.uni-kiel.de}\\[.25em]
    \multicolumn{2}{c}{\normalsize Kiel University}
  \end{tabular}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
On uniformly related machines, makespan minimization admits an efficient
polynomial-time approximation scheme (EPTAS). We show that maximizing the
minimum load admits no EPTAS unless \(\FPT=\Wtwo\). Distinguishing instances with optimum
\(1\) from those with optimum below \(1-2/q\) is \(\Wtwo\)-hard parameterized by \(q\).
For covering, makespan, and load-range minimization we give additive schemes
with error at most \(\eps p_{\max}/s_{\min}\) and running time
\(2^{2^{O(1/\eps)}}\size^{O(1)}\), where \(p_{\max}\) is the largest job
size and \(s_{\min}\) the slowest speed.
\end{abstract}

\section{Introduction}\label{sec:introduction}
We consider scheduling on uniformly related machines.
There are \(m\ge1\) machines with speeds \(s_i>0\) and \(n\) indivisible jobs with work requirements \(p_j>0\).
Job \(j\) takes \(p_j / s_i\) units of time on machine \(i\).
A schedule assigns each job to exactly one machine.
For work \(W_i\) assigned to machine \(i\), define
\[
  C_i=\frac{W_i}{s_i},\qquad C_{\min}=\min_i C_i,\qquad
  C_{\max}=\max_i C_i,\qquad C_{\range}=C_{\max}-C_{\min}.
\]
We call \(C_i\) the \emph{load} of machine \(i\), measured in time.
Covering (\(Q\parallel C_{\min}\)) maximizes \(C_{\min}\) and makespan
minimization (\(Q\parallel C_{\max}\)) minimizes \(C_{\max}\).
The third objective, also called envy, is to minimize the load range \(C_{\range}\).
Write \(\OPT_{\min},\OPT_{\max},\OPT_{\range}\) for the
respective optima and \(\size\) for the input length.

Both makespan minimization and covering admit a polynomial-time approximation scheme (PTAS) on uniformly related machines~\cite{AE,ES,J10}.
Makespan minimization even admits an efficient polynomial-time approximation scheme (EPTAS) in which the degree of the polynomial of input length is independent of the accuracy~\cite{J10}.
The corresponding question for covering has remained open, as emphasized by Brinkop, Fischer, and Jansen~\cite[p.~3]{BFJ}.
We give a conditional negative answer.

An EPTAS for covering returns a schedule of value at least \((1-\eps)\OPT_{\min}\) in time \(f(1/\eps)\size^{O(1)}\), for computable \(f\).
A PTAS allows the exponent of \(\size\) to depend on \(\eps\).
An algorithm with running time \(f(k)\size^{O(1)}\) is fixed-parameter
tractable in \(k\).
\begin{theorem}[Covering gap]\label{thm:gap}
  Given an instance and an integer \(q>2\), distinguishing
  \[
              \OPT_{\min}=1 \qquad\text{from}\qquad
              \OPT_{\min}<1-2/q
  \]
  is \(\Wtwo\)-hard parameterized by \(q\), even when \(n=2m\) and \(\sum_j p_j=\sum_i s_i\).
  Consequently \(Q\parallel C_{\min}\) has no EPTAS unless \(\FPT=\Wtwo\).
\end{theorem}
We prove this theorem by giving a parameterized reduction from \textsc{Set Cover}, i.e., the problem of deciding whether at most \(k\) sets cover a given universe.
This problem is \(\Wtwo\)-complete for parameter \(k\) \cite[p.~905]{DF}.
The reduction gives \(q=O(k^3)\). An EPTAS with accuracy \(\varepsilon=1/q\) would distinguish the two cases in fixed-parameter time, yielding an FPT algorithm for \textsc{Set Cover}.

The hardness result raises the question of which approximation guarantees remain achievable in time  \(f(1/\eps)\size^{O(1)}\). We consider additive error measured against the largest processing time of a single job. This quantity can be arbitrarily large compared with the optimal minimum load.

For the positive result we allow a compact job list. Each of \(d\) types
has positive rational size \(p_t\) and a binary multiplicity
\(a_t\in\mathbb Z_{\ge0}\), with \(n=\sum_t a_t\). The \(m\) positive
rational speeds are listed explicitly. A schedule is a matrix of binary-encoded
nonnegative integer counts \(x_{it}\) with \(\sum_i x_{it}=a_t\) and
\(W_i=\sum_t p_t x_{it}\). Discard types of multiplicity zero. If there are
no jobs, every objective is zero. Otherwise, we write \(p_{\max}=\max_t p_t\) and \(s_{\min}=\min_i s_i\).
\(\frac{p_{\max}}{s_{\min}}\) is the largest processing time of a single job over all job--machine pairs.

\begin{theorem}[Additive schemes]\label{thm:add}
For rational \(0<\eps\le1\), an algorithm running in time
\[
                     2^{\,2^{O(1/\eps)}}\size^{O(1)}
\]
returns three schedules satisfying, respectively,
\[
  C_{\min}\ge\OPT_{\min}-\eps \frac{p_{\max}}{s_{\min}},\quad
  C_{\max}\le\OPT_{\max}+\eps \frac{p_{\max}}{s_{\min}},\quad
  C_{\range}\le\OPT_{\range}+\eps \frac{p_{\max}}{s_{\min}}.
\]
The output consists of type counts per machine.
\end{theorem}

\subsection{Relation to previous work}

\paragraph{Multiplicative approximation.}
Azar and Epstein~\cite{AE} gave a PTAS for covering on related machines.
Epstein and Sgall~\cite[Example~3 and Theorem~2.2]{ES} included covering in
a common framework for scheduling objectives. On identical machines,
Skutella and Verschae~\cite{SV} obtained an efficient scheme even in a
model allowing arrivals and departures with bounded amortized migration.
Jansen and Maack~\cite{JM} gave an EPTAS for max--min allocation on
unrelated machines of a fixed number of types. This includes uniform
machines with a fixed number of distinct speeds. For unrestricted speeds,
the robust schemes of Brinkop, Fischer, and
Jansen~\cite[Theorem~I]{BFJ} allow both relative error and additional
work error on individual machines.

The first EPTAS for uniform-machine makespan is due to Jansen~\cite{J10}.
Assuming \(\FPT\ne\Wtwo\), Theorem~\ref{thm:gap} separates covering from makespan already for
explicit lists and arbitrary computable dependence on the accuracy.

\paragraph{Additive approximation.}
Buchem, Rohwedder, Vredeveld, and Wiese~\cite{BRVW} introduced additive
schemes for load balancing. Their formulation assigns an integral number
of slots of each job-size class to each machine, while allowing fractional
assignments of individual jobs to slots. Their rounding algorithm accepts
distinct load intervals for every machine. The difficulty with many
different intervals lies in finding the slots. For identical machines
with high job multiplicities, Jansen, Kahler, and Zwanger~\cite[full version,
Theorem~3]{JKZ} obtained a running time of
\((m p_{\max})^{O(1/\eps)}\) for integral sizes and error \(\eps p_{\max}\).

Jansen, Ohnesorge, and Schumacher~\cite{JOS} apply their mixed integer-cone algorithm to the slot-MILP of Buchem, Rohwedder, Vredeveld, and Wiese~\cite{BRVW} to obtain additive schemes for all three objectives.
On identical machines their dependence on accuracy is doubly exponential.
On uniform machines with \(\tau\) distinct speeds their running time is
\(2^{\tau\log(\tau+1)2^{O(1/\eps)}}\size^{O(1)}\)
\cite[Theorems~25 and~26, Corollary~28]{JOS}. For covering and makespan
their error on machine \(i\) is at most \(\eps p_{\max}/s_i\), a finer
guarantee on fast machines. For the range they obtain error \(\eps p_{\max}/s_{\min}\).

Theorem~\ref{thm:add} removes the speed count from the parameter dependence
at the common scale \(p_{\max}/s_{\min}\). We use the constructive cone
theorem and the slot-rounding algorithm as subroutines. We pool very fast
machines and distribute their jobs afterwards. For slower machines, the
challenge is to group nearby speeds even when a small speed difference
translates into a large difference in required work. Our approach is
related to two ideas from high-multiplicity scheduling. For instances in which all machines have sufficiently large capacity, Brinkop, Fischer,
and Jansen~\cite[Section~4]{BFJ24} construct fractional schedules in which
every machine receives a share of each abundant job
type. Rohwedder~\cite[Sections~2 and~4]{R25} uses one abundant job size as a
pivot, grouping machines with large work targets by their remainders
modulo that size. In our setting, all jobs may have different sizes.
For large targets, we show that nearly balanced exchanges yield a slot
assignment in which every slow machine has a reserve of work from the
same size class. These reserves let us group machines by speed and residue and
correct for individual work requirements afterwards. A Steinitz ordering
keeps errors from accumulating as we transfer work between machines.
The number of groups is bounded by a function of the desired accuracy.
Sections~\ref{sec:interval}--\ref{sec:round} prove Theorem~\ref{thm:add}.

\section{The covering gap}\label{sec:hardness}

We prove Theorem~\ref{thm:gap} by a reduction from \textsc{Set Cover}.
Two difficulties determine the construction. First, the reciprocal gap must
be bounded in terms of the budget \(k\) alone, even for arbitrarily large
universes. We record three sums for each selection position. The
universe size affects the length of the computation and the capacity
of the counters but leaves their number unchanged. Second, a scheduling instance has
no way to tell a job which step of that computation it belongs to. We
encode successive steps at successive powers of two.
A second accounting of the jobs, with weights growing more slowly than their work, will force every schedule with minimum load at least \(1-2/q\) to respect those steps.

\subsection{Certifying a cover with three sums per set}

Let the universe be \(\{1,\ldots,d\}\). Append an empty set to the family
and denote the resulting sets by \(S_1,\ldots,S_R\). A cover of size at most
\(k\) can be written as a choice of one set in each of \(k\) positions,
allowing repetitions and padding with the empty set. Assign each element
to one position whose set contains it. If position \(j\) uses set \(S_u\)
and is assigned \(h\) elements, the labels of its \(h\) witnesses should
all be \(u\). We can certify this condition using their number, sum and
sum of squares.

More precisely, form \(k\) blocks of three coordinates each, with common
target
\[
  \tau=(d+1,dR+1,dR^2+1).
\]
We give lists of options and ask for one option from each list so that
their sum equals the concatenation of the \(k\) targets. An option is zero
outside its indicated block.
\begin{itemize}
\item For each position \(j\), its list contains an option \((u,h)\) for
  \(1\le u\le R\) and \(0\le h\le d\). Its contribution in block \(j\) is
  \(\tau-h(1,u,u^2)\).
\item For each element \(e\), its list contains a witness \((j,w)\) for
  every position \(j\) and every \(w\) with \(e\in S_w\). Its contribution
  in block \(j\) is \((1,w,w^2)\).
\end{itemize}
The extra unit in each component of \(\tau\) ensures that every option
has exactly three positive entries. We will use this property below.

A cover gives choices meeting all targets by the assignment just
described. Conversely, suppose position \(j\) chooses \((u,h)\) and
receives witnesses with labels \(w_1,\ldots,w_t\). The three equations
in its block give
\[
 t=h,\qquad \sum_{\ell=1}^t w_\ell=hu,\qquad
 \sum_{\ell=1}^t w_\ell^2=hu^2.
\]
Thus \(\sum_{\ell=1}^t(w_\ell-u)^2=0\). Every witness in this block uses
the chosen set, including when labels occur repeatedly. Each element
contributes a witness, so the chosen sets cover the universe.

\begin{example}\label{ex:hard-witness}
Take \(S_1=\{a\}\), \(S_2=\{a,b\}\), \(S_3=\{b,c\}\) and
\(S_4=\varnothing\), with \(k=2\). The target is \((4,13,49)\) in
each block. Choose \((2,2)\) and \((3,1)\) for the two positions,
leaving deficits \((2,4,8)\) and \((1,3,9)\). Witnesses for \(a,b\)
using \(S_2\) fill the first deficit, and a witness for \(c\) using
\(S_3\) fills the second. In the first block one could try to witness
\(a\) with \(S_1\) and \(b\) with \(S_3\). Their count and sum would
still be correct, but their squares sum to \(10\) instead of \(8\).
\end{example}

\subsection{From lists to bounded counters}\label{sec:hard-counters}

A program has \(K\) integer counters in \(\{0,\ldots,N\}\), initially
zero, and a prescribed final vector. A \emph{shift} adds a fixed integer
\(s\), with \(|s|\le N\), to one counter. A \emph{controlled step} names
three distinct counters and adds \((-t,t,t)\) to them in the specified
order, for a choice of \(t\in\{0,1\}\). A program is feasible if some
choices of the bits reach the final vector while respecting all bounds
after every step.

Two consecutive shifts \(+N,-N\) on a counter test for zero.
The first shift is feasible only at zero, and the second restores zero.

\begin{lemma}\label{lem:hard-program}
The lists above admit a selection meeting all targets if and only if a
program with \(K=3k+3\) counters is feasible. Its capacity \(N\) and
length \(H\) are polynomial in \(k,d+1,R\).
\end{lemma}
\begin{proof}
Use one counter per coordinate, two flags \(A,B\), and a counter \(Z\)
holding the number of choices still available in the current list.
At the start of each list shift \(Z\) by \(+1\). At the end test it for
zero. We describe how to process an option with positive coordinates
\((v_1,v_2,v_3)\) on counters \(X_1,X_2,X_3\). Both flags enter at zero.

First apply a controlled step to \((Z,A,X_1)\). Its bit \(f\) decides
whether to take the option. This spends \(f\) units of \(Z\), puts \(f\)
in \(A\), and adds \(f\) to \(X_1\). We reserve one unit of each of
\(X_2,X_3\) for the last step. To record the remaining \(v_i-1\) units
of each \(X_i\), repeat the following operation, starting with \(A\)
as the active flag.
Apply a controlled step to the active flag, the other flag and \(X_i\),
in this order. Test the formerly active flag for zero and switch the
roles of the flags. Indeed, if the active flag holds \(f\) and the
step chooses \(t\), its new value \(f-t\) must be zero. Thus the same
bit is copied to the other flag and added to \(X_i\).

Finally apply a controlled step to the active flag, \(X_2\) and \(X_3\),
and test that flag for zero. This forces the same bit once more and
clears both flags. The option has added \(f(v_1,v_2,v_3)\) to its
block. The lower bound on \(Z\) permits at most one selection in a
list, and its final zero test requires one, even ruling out empty lists.
Require the target on every block and zero on \(A,B,Z\) at termination.

Let \(P\) be the number of options and \(T\) the sum of their
\(\ell_1\)-norms. We may take \(N=1+T+k\|\tau\|_1\), including room
for the prescribed endpoint. The construction uses
\(H=O(P+T+k+d)\) steps. There are at most \(kR(d+1)+dkR\) options,
each of norm \(O((d+1)R^2)\). In particular, expanding a coordinate
into unit increments takes polynomial time here.
\end{proof}

\subsection{Storing a counter in the unused jobs}

We next encode any such program by a scheduling instance. At target
one a machine's speed equals its required work, which we call its
\emph{demand}. A job at level \(h\) has work \(2^h\) times its listed,
or normalized, size. A machine at stage \(h\) has demand \(2^h\) times
its listed demand. Stage \(h\), for \(0\le h<H\), will implement step
\(h+1\) by pairing an \emph{old} job of level \(h\) with a \emph{fresh}
job of level \(h+1\). Unused fresh jobs carry the new counter values
to the next stage. These descriptions concern only the sizes of jobs
and speeds of machines. Every job is available to every machine.

\paragraph{Separating counters.}
We need a small offset \(\beta_r\) for each counter \(r\) such that an
old job and a fresh job cannot impersonate a pair from a third counter.
For \(1\le r\le K\) put
\[
 t_r=r+(3K+1)r^2,\qquad S=1+t_K,\qquad
 \beta_r=\frac{t_r}{100S}.
\]
The remainder and quotient of \(t_r\) upon division by \(3K+1\)
encode the same two moments used to check set labels. In fact,
\begin{equation}\label{eq:hard-tags}
 \beta_x+2\beta_y=3\beta_r\quad\Longrightarrow\quad x=y=r .
\end{equation}
Reducing the integer equation modulo \(3K+1\) gives \(x+2y=3r\)
since both sides lie between \(0\) and \(3K\). The remaining equation
is \(x^2+2y^2=3r^2\), so \((x-r)^2+2(y-r)^2=0\).
All offsets lie in \((0,1/100)\). Set
\[
 G_0=700S,\qquad G=100G_0,\qquad \gamma=1/G .
\]
The offsets and all multiples of \(1/7\) lie on the \(1/G_0\) grid.
We use \(\gamma\) to distinguish auxiliary jobs below.

\paragraph{Two representations of the same work.}
Let \(M=1000\). For counter \(r\) put \(\theta_r=M+\beta_r\) and define
two triples of main job sizes and one triple of main demands by
\[
 \begin{aligned}
 U^{(r)}&=\theta_r+(16,-3,15)/7,&
 V^{(r)}&=\theta_r+(0,7,21)/7,\\
 T^{(r)}&=3\theta_r+(30,39,15)/7.
 \end{aligned}
\]
A scalar is added to each entry of a triple. Index entries by \(0,1,2\).
Both job triples have total size \(W_r=3\theta_r+4\), and the demand
triple sums to \(3W_r\). The \emph{profile} of value \(a\) consists of
\(a\) copies of each \(U^{(r)}\) type and \(N-a\) copies of each
\(V^{(r)}\) type. Its \(3N\) jobs have total normalized size \(NW_r\)
for every \(a\). Hence neither the number of jobs nor their total work
reveals the counter value.

Supply the profile of zero for every counter at level zero. At each
stage create \(N\) machines of each main demand type for every counter.
For a shift by \(s\) on a counter, supply at the fresh level \(N+s\)
copies of each of its \(U\) types and \(N-s\) copies of each of its
\(V\) types. Use \(s=0\) for every other counter. A controlled step
starts with \(s=0\) everywhere and uses the additions described below.

For the moment suppose that all old main jobs are used in exact
old--fresh pairs on main machines, with fresh main jobs. The factor
two between levels gives the normalized equation
\(\text{old size}+2\cdot\text{fresh size}=\text{demand}\).
The difference of the offset terms has absolute value less than
\(1/7\), so it must vanish separately from the multiples of \(1/7\).
By~\eqref{eq:hard-tags} both jobs and the machine belong to one
counter. Dropping its superscript, the only equalities are
\begin{equation}\label{eq:hard-pairs}
 \begin{aligned}
 U_0+2V_1&=T_0,& U_1+2V_2&=T_1,& U_2+2V_0&=T_2,\\
 V_0+2U_2&=T_0,& V_1+2U_0&=T_1,& V_2+2U_1&=T_2 .
 \end{aligned}
\end{equation}
The design of the triples can be read from these equalities. Each
demand \(T_i\) should accept either \(U_i\) with \(V_{i+1}\) or
\(V_i\) with \(U_{i-1}\), with indices modulo three. Summing the
resulting equations \(U_i+2V_{i+1}=V_i+2U_{i-1}\) forces the two
triples to have equal total work. The chosen offsets also exclude
all other pairs, as one checks by subtracting each of the six old
offsets from each demand offset and testing the half-difference.
With entering value \(a\), each demand type uses
\(a\) pairs from the first line and \(N-a\) from the second. The unused
numbers of copies of each fresh \(U\) and \(V\) type are therefore
\begin{equation}\label{eq:hard-update}
 (N+s)-(N-a)=a+s,\qquad (N-s)-a=N-(a+s).
\end{equation}
They form the new profile, and both counts are nonnegative exactly
when the shift is legal.

\subsection{Synchronizing three changes with one cycle}

A controlled step must allow two choices for the fresh supply of
three counters. Each choice must act on \emph{all three} at once.
We obtain this dependence from the two perfect matchings of a cycle.
Call the affected counters \(r_0,r_1,r_2\), in the order of the signs
\((-,+,+)\). Row \(i\) of Table~\ref{tab:hard-cycle} refers to counter
\(\rho_i=r_{c_i}\). Each row adds three objects to the unshifted
construction. Their normalized sizes and demands are
\[
 \begin{array}{ll}
 \text{one extra fresh main job} & M+a_i/7+\beta_{\rho_i},\\
 \text{one old auxiliary job }J_i & M+x_i/7+\gamma-2\beta_{\rho_i},\\
 \text{one auxiliary machine }D_i & 3M+d_i/7+\gamma .
 \end{array}
\]
The extra main job is an ordinary copy of an existing type. Its offset
cancels the offset in \(J_i\) when the two are paired. To allow \(J_i\)
to serve either \(D_i\) or \(D_{i+1}\), we need
\(d_i=x_i+2a_i\) and \(d_{i+1}=x_i+2b_i\). Once the two lists of
offsets are chosen, these equations determine the \(x_i\)'s from
\(x_1=0\) by \(x_{i+1}=x_i+2(b_i-a_{i+1})\). The recurrence closes
because the two lists have equal sums. The table also checks that
no unintended edges arise.

\begin{table}[!htb]
\centering
\caption{The nine rows for a controlled step. The right half lists
\(x_i+2z\) for all main offsets \(z\). Bold entries are exactly those
appearing in the \(d\) column, which has distinct entries.}
\label{tab:hard-cycle}
\small
\setlength{\arraycolsep}{5.7pt}
\(\begin{array}{@{}rrrrrr@{\qquad}rrrrrr@{}}
 \toprule
 \multicolumn{6}{c}{\text{Construction}}&
 \multicolumn{6}{c}{x_i+2z}\\
 \cmidrule(r){1-6}\cmidrule(l){7-12}
 i & c_i & a_i & b_i & x_i & d_i & z=16 & -3 & 15 & 0 & 7 & 21\\
 \midrule
 1 & 2 & -3 & 7 & 0 & -6 & 32 & \boldsymbol{-6} & 30 & 0 & \mathbf{14} & 42\\
 2 & 0 & 0 & 15 & 14 & 14 & 46 & 8 & \mathbf{44} & \mathbf{14} & 28 & 56\\
 3 & 1 & -3 & 7 & 50 & 44 & 82 & \mathbf{44} & 80 & 50 & \mathbf{64} & 92\\
 4 & 0 & 21 & -3 & 22 & 64 & 54 & \mathbf{16} & 52 & 22 & 36 & \mathbf{64}\\
 5 & 1 & 15 & 0 & -14 & 16 & 18 & -20 & \mathbf{16} & \boldsymbol{-14} & 0 & 28\\
 6 & 2 & 16 & 0 & -46 & -14 & \boldsymbol{-14} & -52 & -16 & \boldsymbol{-46} & -32 & -4\\
 7 & 1 & 16 & 21 & -78 & -46 & \boldsymbol{-46} & -84 & -48 & -78 & -64 & \boldsymbol{-36}\\
 8 & 0 & 7 & 16 & -50 & -36 & \boldsymbol{-18} & -56 & -20 & -50 & \boldsymbol{-36} & -8\\
 9 & 2 & 15 & 21 & -48 & -18 & -16 & -54 & \boldsymbol{-18} & -48 & -34 & \boldsymbol{-6}\\
 \bottomrule
\end{array}\)
\end{table}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
  old/.style={circle,draw=ink,line width=.55pt,fill=white,inner sep=.65pt,
              minimum size=5.1mm,font=\scriptsize,text=ink},
  dem/.style={rectangle,draw=ink,line width=.55pt,fill=ink!8,inner sep=1pt,
              minimum size=4.5mm,font=\scriptsize,text=ink},
  idle/.style={draw=ink!65,dash pattern=on 1.1pt off 1.3pt,line width=.65pt},
  used/.style={draw=accent,line width=1.65pt}]
\foreach \bit/\offset in {0/0,1/6.1}{
  \begin{scope}[xshift=\offset cm]
    \foreach \i in {1,...,9}{
      \coordinate (D\i) at ({90-40*(\i-1)}:2.14);
      \coordinate (J\i) at ({70-40*(\i-1)}:2.14);
    }
    \foreach \i [evaluate=\i as \nexti using {int(mod(\i,9)+1)}] in {1,...,9}{
      \ifnum\bit=0
        \draw[used] (J\i) -- (D\i);
        \draw[idle] (J\i) -- (D\nexti);
      \else
        \draw[idle] (J\i) -- (D\i);
        \draw[used] (J\i) -- (D\nexti);
      \fi
    }
    \foreach \i in {1,...,9}{
      \node[old] at (J\i) {\(J_{\i}\)};
      \node[dem] at (D\i) {\(D_{\i}\)};
    }
    \node[font=\bfseries,text=accent] at (0,.58) {\(t=\bit\)};
    \ifnum\bit=0
      \node[text=ink] at (0,.01) {\(J_i\to D_i\)};
      \node[font=\small,text=ink] at (0,-.55) {offset \(a_i\)};
    \else
      \node[text=ink] at (0,.01) {\(J_i\to D_{i+1}\)};
      \node[font=\small,text=ink] at (0,-.55) {offset \(b_i\)};
    \fi
  \end{scope}
}
\end{tikzpicture}
\caption{Each solid edge pairs \(J_i\) with an auxiliary machine using
a fresh job of the indicated offset. Dashed edges show the alternatives.
A single edge forces the matching for all three counters.}
\label{fig:hard-cycle}
\end{figure}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:hard-stage}
Suppose a stage uses all entering profiles and all its old auxiliary
jobs in exact old--fresh pairs, one per machine. The possible unused
fresh main jobs are precisely the profiles obtained by a legal program
step. No auxiliary job of the next stage is used.
\end{lemma}
\begin{proof}
Modulo \(1/G_0\), an old main job contributes zero and an old auxiliary
job contributes \(\gamma\). A fresh auxiliary job would contribute
\(2\gamma\). Since \(0,\gamma,2\gamma,3\gamma\) are distinct modulo
\(1/G_0\) and demands have residue zero or \(\gamma\), every fresh
job used is main. Main machines take old main jobs and auxiliary
machines take old auxiliary jobs. Equation~\eqref{eq:hard-update}
settles a fixed shift.

For a controlled step, suppose \(J_i\) goes to \(D_j\) with a fresh
job from counter \(r\) of integer offset \(z\). Equality gives
\[
  (x_i+2z-d_j)/7+2(\beta_r-\beta_{\rho_i})=0.
\]
Again the offset difference has magnitude less than \(1/7\). Thus
\(r=\rho_i\), and Table~\ref{tab:hard-cycle} gives exactly
\[
 (j,z)=(i,a_i)\qquad\text{or}\qquad (j,z)=(i+1,b_i)
 \quad\text{with row indices modulo nine}.
\]
If \(J_i\) takes \(D_i\), then \(J_{i-1}\) must take \(D_{i-1}\),
and so on around the cycle. The only other matching sends every
\(J_i\) to \(D_{i+1}\) (Figure~\ref{fig:hard-cycle}).

The first matching consumes one fresh job of offset \(a_i\) for each row \(i\) and restores the
unshifted supply. In each of counters \(r_1,r_2\), the \(a_i\) entries
are the three \(U\) offsets, while the \(b_i\) entries are the three
\(V\) offsets. In \(r_0\) the roles are reversed. The second matching
therefore leaves \(N+1\) of each \(U\) and \(N-1\) of each \(V\) in
\(r_1,r_2\), and the reverse in \(r_0\). By~\eqref{eq:hard-update}
these stocks realize shifts \((-1,1,1)\). Either matching extends
to exact pairs precisely when the shifts respect capacity.
\end{proof}

\begin{example}[Reading the bit from the remaining jobs]
Let \(N=3\) and suppose the entering values of \(r_0,r_1,r_2\) are
\((2,1,0)\). For \(r_1\) the old jobs at level \(h\) require one
copy of each fresh \(V\) type and two of each fresh \(U\) type at
level \(h+1\), by~\eqref{eq:hard-pairs}. The left matching in
Figure~\ref{fig:hard-cycle} leaves three of each type available for
these pairs. The unused jobs then give one \(U\) triple and two
\(V\) triples, preserving value one. The right matching leaves four
of each \(U\) type and two of each \(V\) type available. It therefore
leaves two \(U\) triples and one \(V\) triple unused, encoding value
two with exactly the same total work. The same matching fixes the
other two updates, so the possible next vectors are \((2,1,0)\)
and \((1,2,1)\).
\end{example}

\subsection{Why a near cover must follow the program}

To check the final vector, add \(3KN\) common jobs of work \(C2^H\)
with \(C=100000\). For every job of normalized size \(p\) in the
prescribed final profiles, create a terminal machine of demand
\((C+p)2^H\). Thus a feasible execution gives an exact cover, by
Lemma~\ref{lem:hard-stage} followed by pairing each remaining job
with one common job on its terminal machine.

The converse must exclude schedules that use many small jobs in
place of one large job, or that send a large job to an earlier stage.
Rounding the work of an arbitrary bundle at stage \(h\) to the
\(1/G\) grid would be invalid, since jobs from much earlier levels
can have much finer spacing in its units. We first force the levels
of every bundle and only then use the grid.

\begin{lemma}\label{lem:hard-forcing}
Put
\[
 q=20G(C+M+20),\qquad \alpha=1-2/q.
\]
Total work equals total demand. In every schedule of minimum load
at least \(\alpha\), each stage machine receives exactly one old and
one fresh job, each terminal machine receives one common job and
one level-\(H\) main job, and every demand is met with equality.
\end{lemma}
\begin{proof}
For each counter \(r\), the initial jobs and the ordinary fresh
supplies have total work
\[
 NW_r\left(1+2\sum_{h=1}^H2^h\right)
 = NW_r\left(3\sum_{h=0}^{H-1}2^h+2^H\right).
\]
The right side counts the main demands and the profile part of the
terminal demands. This identity holds for any fixed shifts because
the two triples have equal work. The common jobs supply the common
parts of the terminal demands, and in each row of
Table~\ref{tab:hard-cycle} the two added jobs balance the added demand
by \(x_i+2a_i=d_i\). This proves balance independently of feasibility.

Assign an auxiliary weight \(\kappa^h\) to each noncommon job at level
\(h\), with \(\kappa=9/5\), and weight \(50\kappa^H\) to each common
job. Since \(\kappa<2\), moving down one level reduces the upper
bound on work per unit weight by a factor \(\kappa/2\). Since
\(\kappa^2>1+\kappa\), moving up two levels already costs more weight
than one intended pair. All normalized noncommon sizes lie in
\([980,1020]\) and normalized stage demands in \([2980,3020]\).

\paragraph{Stage machines.}
Measure work in units of \(2^h\) and weight in units of \(\kappa^h\)
at stage \(h\). We claim that every bundle meeting an \(\alpha\)
fraction of the demand weighs at least \(1+\kappa\), with equality
only for the intended levels. A common job, a job from level at
least \(h+2\), or two jobs from level \(h+1\) each force a strict
inequality. If all jobs have level at most \(h\), their work per
weight is at most \(1020\). As \(2/q<10^{-6}\),
\[
  2980\alpha>2958=(2+\kappa/2)1020>(1+\kappa)1020.
\]
Thus such a bundle also weighs strictly more than \(1+\kappa\).
With one level-\((h+1)\) job there remains work greater than
\((\kappa/2)1020\). Jobs below level \(h\) supply at most this
much work per unit weight, so they alone would require weight
greater than one. A level-\(h\) job supplies exactly the missing
unit of weight, and any extra job makes the bound strict.

\paragraph{Terminal machines.}
In units of \(2^H\) and \(\kappa^H\), the weight lower bound is \(51\).
With no common job the required weight is at least
\(\alpha(C+980)/1020>51\). Two common jobs weigh \(100\). With one
common job the remaining work is at least
\(\alpha(C+980)-C>918=(\kappa/2)1020\). As above, weight one is
necessary and equality requires exactly one level-\(H\) job.

\paragraph{Summing the weights.}
The total weight of the initial jobs, ordinary fresh supplies and
common jobs equals the sum of the lower bounds for the main and
terminal machines. After division by \(3KN\), this is the identity
\[
 1+2\sum_{h=1}^H\kappa^h+50\kappa^H
 =(1+\kappa)\sum_{h=0}^{H-1}\kappa^h+51\kappa^H .
\]
Each auxiliary row at stage \(h\) adds exactly
\((1+\kappa)\kappa^h\) on both sides. Every machine must therefore
attain its weight bound, proving the claimed structure.

\paragraph{Exact work.}
Divide each bundle and its demand by \(2^h\) at a stage or by \(2^H\)
at a terminal. The forced levels put both quantities on the \(1/G\)
grid. The allowed shortfall in these units is at most
\[
  (1-\alpha)(C+M+20)=1/(10G)<1/G .
\]
Consequently each machine receives at least its full demand.
Balance forces equality on every machine.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Apply the construction to the program of Lemma~\ref{lem:hard-program}.
A cover of size at most \(k\) gives a feasible execution and an exact
schedule. Balance implies \(\OPT_{\min}\le1\), so the optimum is one.

Conversely, suppose a schedule attains \(1-2/q\) or more.
Lemma~\ref{lem:hard-forcing} makes all pairs exact. At stage zero
all initial jobs must be used as old jobs. At each subsequent stage
\(h<H\), every remaining level-\(h\) job must be used there, since no
later machine can take it. Lemma~\ref{lem:hard-stage} now applies
inductively. It preserves the auxiliary jobs of the next stage and
leaves precisely the profiles of a legal execution. At level \(H\)
the common job on each terminal machine leaves a specified main size
to be filled. That size determines its counter and type uniquely,
since the six offsets are distinct and the tags vary by less than
\(1/7\). Thus the execution reaches the prescribed final vector and
yields a set cover of size at most \(k\). In particular every no-instance has
\(\OPT_{\min}<1-2/q\).

Multiplying all job sizes and machine speeds by \(G\) gives positive integers
without changing loads. The initial jobs, ordinary supplies and
common jobs number \(6KN(H+1)\), twice the number of main and
terminal machines. Each auxiliary row adds two jobs and one machine,
so \(n=2m\). Every number has \(O(H+\log(K+2))\) bits, and the
\(O(KN(H+1))\) jobs and machines can be listed explicitly in
fixed-parameter time. Finally \(G=O(K^3)\), so \(q=O(k^3)\) depends
only on the budget.

Since \textsc{Set Cover} parameterized by \(k\) is
\(\Wtwo\)-complete~\cite{DF}, the gap problem is \(\Wtwo\)-hard.
Running a multiplicative EPTAS at accuracy \(1/q\) and comparing
the returned minimum load with \(1-1/q\) would decide
\textsc{Set Cover} in fixed-parameter time, implying
\(\FPT=\Wtwo\).
\end{proof}

\section{One interval problem for three objectives}\label{sec:interval}

Henceforth divide every job size by \(p_{\max}\) and every speed by
\(s_{\min}\). We reuse the notation \(p_t,s_i\) for the normalized
data. All sizes lie in \((0,1]\), all speeds are at least one, and load
times have been divided by \(p_{\max}/s_{\min}\). The task is now to incur additive error at most \(\eps\).
The speed-weighted average load is
\[
A=\frac{\sum_t a_t p_t}{\sum_i s_i}
 =\frac{\sum_i s_iC_i}{\sum_i s_i}
 \in[C_{\min},C_{\max}].
\]

\subsection{Localizing the optimal loads}

\begin{lemma}[Balancing]\label{lem:balance}
Every schedule has a replacement with minimum load at least as large,
maximum load at most as large, and range at most one.
\end{lemma}
\begin{proof}
If \(C_i-C_j>1\) for a maximum-load machine \(i\) and a minimum-load
machine \(j\), move any job of size \(p\) from \(i\) to \(j\). The new
donor load is at least \(C_i-1>C_j\), and the new recipient load is at
most \(C_j+1<C_i\). Both endpoints can only improve. The change in the
potential \(\sum_i s_i C_i^2\) is
\[
          -2p(C_i-C_j)+p^2(1/s_i+1/s_j)<0.
\]
There are only finitely many assignments, so the procedure terminates.
\end{proof}

The lemma concerns existence. Iterating over individual jobs could take
exponential time on a compact input. For each of the three objectives
separately, it proves that there is an optimal schedule with all loads
in \([\max\{0,A-1\},A+1]\). We use this to bound the number of intervals
to be tested. Put
\begin{equation}\label{eq:accuracy}
 Q=\lceil 10/\eps\rceil,\quad \alpha=1/Q,\quad
 e=\alpha^2/100,\quad \Delta=2\alpha+3e .
\end{equation}
Here \(Q\) is a discretization parameter, independent of the gap parameter
\(q\) in the preceding sections. We use \(\alpha\) for the width of a
job-size class and \(e\) for smaller errors incurred before rounding.

\begin{proposition}[Interval oracle]\label{prop:oracle}
Given a rational interval with
\[
                      0\le\ell\le A\le u,\qquad u-\ell\le 2 ,
\]
an algorithm either certifies that no schedule has every load in
\([\ell,u]\), or returns a schedule with every load in
\([\ell-\Delta,u+\Delta]\). It takes time
\(2^{2^{O(Q)}}\size^{O(1)}\), including the encoding of the endpoints.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:add} given Proposition~\ref{prop:oracle}]
Try all \((Q+1)^2\) intervals
\begin{equation}\label{eq:grid}
    [\,\max\{0,A-j\alpha\},\,A+k\alpha\,],
                 \qquad j,k\in\{0,\ldots,Q\}.
\end{equation}
This is the interval enumeration used for the range in
\cite[Theorem~26]{JOS}, applied here to all three objectives.
From the schedules returned, retain one with the largest minimum
load, one with the smallest maximum load, and one with the smallest
range. The three schedules may differ.

For any one objective, round the two endpoints of a balanced optimal
schedule outwards to the grid in~\eqref{eq:grid}. Each endpoint moves by
at most \(\alpha\), including when the left endpoint is clamped at zero.
This interval is feasible, so the oracle returns a schedule.
The loss in either one-sided objective is at most \(\alpha+\Delta\).
For the range the loss is at most
\[
                2(\alpha+\Delta)=6\alpha+6e\le\eps .
\]
Multiplying by the original ratio \(p_{\max}/s_{\min}\) restores the original time units. The number of
calls is polynomial in \(Q=O(1/\eps)\), which gives the claimed time.
\end{proof}

\subsection{Fast machines can share a single pool}\label{sec:pool}

Fix an oracle interval. Write \(S=2/\alpha\), let
\(\fast=\{i:s_i\ge S\}\) be the fast machines, and let \(\slow\) consist
of the remaining slow machines. At least one machine is slow since
\(s_{\min}=1\). With \(\Sigma=\sum_{i\in\fast}s_i\), replace the fast
machines by one row, called the pool, whose work interval is
\([\ell\Sigma,u\Sigma]\). A slow row \(i\) has work interval
\([\ell s_i,u s_i]\). Aggregation preserves feasibility in this direction.
The following observation explains how to undo it after rounding.

\begin{lemma}[Prefix cuts]\label{lem:pool}
Suppose \(\Sigma>0\) and the pool receives whole jobs of total work
\(P_F\in[\ell\Sigma-2\alpha,u\Sigma+2\alpha]\).
They can be distributed over the fast machines in polynomial time with
all fast loads in \([\ell-\alpha,u+\alpha]\), even with binary multiplicities.
\end{lemma}
\begin{proof}
Order the fast machines arbitrarily, and order the pool jobs in consecutive
batches by type. Put \(A_F=P_F/\Sigma\). After fast machine \(i\), cut at
the end of the shortest prefix of jobs whose work reaches
\(A_F\sum_{j\le i}s_j\), summing over the chosen fast order.
The cut may coincide with the preceding cut. Each cumulative overshoot
\(z_i\) lies in \([0,1)\), since each job has size at most one. The
initial and final overshoots are zero. The work between two consecutive
cuts is \(A_Fs_i+z_i-z_{i-1}\), giving
\[
    |C_i-A_F|\le 1/s_i,\qquad
    2\alpha/\Sigma+1/s_i\le \alpha^2+\alpha/2\le\alpha .
\]
These inequalities prove both bounds. Within a batch, a cut is found by
one division and a ceiling. Scanning the types and machines requires
no expansion of a batch.
\end{proof}

We keep a pool row with zero work when \(\fast=\varnothing\).
All sizes are positive, so this row is empty and can be dropped before
rounding. Write \(r=|\slow|+1\) for the number of rows including the pool.

\subsection{Slots and the mixed integer cone}\label{sec:slots}

Partition the exact job types into classes
\[
  J_c=\{t:(c-1)\alpha<p_t\le c\alpha\},\qquad 1\le c\le Q.
\]
Let \(n_c=\sum_{t\in J_c}a_t\) and \(P_c=\sum_{t\in J_c}p_ta_t\).
For a nonempty class its input mean is \(\mu_c=P_c/n_c\).
We call \(J_1\) small and the other classes large. A \emph{row} is
a vector \(z=(z_t)_{t=1}^d\), where \(0\le z_t\le a_t\) is the
possibly fractional number of copies of type \(t\) assigned to it.
Its job counts and amounts of work are
\[
      x_c(z)=\sum_{t\in J_c}z_t,\qquad
      W_c(z)=\sum_{t\in J_c}p_tz_t,\qquad
      W(z)=\sum_c W_c(z).
\]
We require \(x_c(z)\) to be integral for \(c\ge2\). These counts
are the numbers of slots in the large classes. The small class
remains divisible, in the sense that even its count can be fractional.
A collection of rows is a \emph{slot assignment} if it satisfies
these requirements and uses the whole input, \(\sum_i z_{it}=a_t\)
for every \(t\). We write \(W_{ic},x_{ic}\) for the corresponding
quantities of row \(i\). Section~\ref{sec:round} rounds a slot
assignment to whole jobs at a cost of at most \(2\alpha\) work per row.

We will describe a family of permissible rows by a bounded rational
polytope, with a few designated integer coordinates. The following
form of the mixed integer-cone theorem explains why grouping the rows
is crucial.

\begin{theorem}[Jansen, Ohnesorge, and Schumacher, {\cite[Theorem~1]{JOS}}]
\label{thm:cone}
Let \(\mathcal P_1,\ldots,\mathcal P_\tau\) be bounded rational polytopes
in \(\mathbb R^{\nu+b}\). For each \(j\), choose a multiset of
generators from \(\mathcal P_j\cap(\mathbb Z^\nu\times\mathbb R^b)\).
One may impose rational linear constraints on the generator counts and
the coordinate sums of the generators of each type, including constraints
linking different types. Feasibility can be decided, and a feasible
collection of rational generators with integer multiplicities constructed,
in time
\begin{equation}\label{eq:cone}
         2^{\,\tau\log(\tau+1)\,2^{O(\nu)}}\,\Lambda^{O(1)},
\end{equation}
where \(\Lambda\) is the binary length of this description.
\end{theorem}

This is the zero-cost case of the cited theorem. Here we prescribe the
count for each type. We use one generator per row, requiring the sums of
their \(z\)-coordinates to be the \(a_t\)'s. Every polytope contains
the continuous coordinates \(z_t\) and the \(Q-1\) integer coordinates
\(x_c\) for \(c\ge2\), with the box constraints and defining equalities
above. One type, of count one, describes the pool with
\(\ell\Sigma\le W(z)\le u\Sigma\). Additional fields unused by a type
are fixed to zero so all polytopes have the same dimension. The number
of continuous variables, even one per input type or machine, enters only
the polynomial factor in~\eqref{eq:cone}. The aim is to keep
\(\nu\le Q\) and \(\tau\) polynomial in \(Q\).

\subsection{Small targets and the obstacle for large targets}\label{sec:low}

Let \(T_0\) be a threshold polynomial in \(Q\), specified in
\eqref{eq:buffer-parameters} below. When \(\ell<T_0\), every slow
row has an upper work target of at most \((T_0+2)S\). Round the lower
work target \(\ell s_i\) down and the upper work target \(u s_i\) up
to multiples of \(e\). Each occupied pair of rounded endpoints gives
a type with exactly that work interval and with count equal to the
number of slow machines having the pair. There are at most
\[
               \bigl(2+\lceil (T_0+2)S/e\rceil\bigr)^2
\]
pairs. A feasible schedule gives a feasible collection of generators
by aggregating the fast machines. Conversely, assign the returned rows
of each type to its machines in any order. Each slow row misses either
endpoint by at most \(e\) work, and the pool obeys its exact interval.

The same calculation fails for arbitrarily large \(\ell\). Even in a
fixed range of speeds, a grid with step \(e\) in work could have a
number of occupied points growing with \(\ell\). Simply allowing a
row to use a convex combination of speeds loses the identity of the
machine it must eventually serve. Our solution will allow this mixing
and then correct it. An essential ingredient is a supply of work of a
predictable size on every slow row.

\section{A common reserve of work on slow machines}\label{sec:reserve}

Throughout this section \(\ell\ge T_0\). We prove that whenever the
interval is feasible, there is a slot assignment with a reserve from
one class on \emph{every} slow row. The amount is proportional to the
target, so a small relative change of speed can be corrected with
this reserve. If the class is large, we will transfer whole slots. It
then matters how much work a slot carries. With many slots, a small
error in estimating the work of each one could accumulate beyond our
entire error budget. We therefore control the discrepancy of the
\emph{total} work of a class from its count times the input mean.

\subsection{What the reserve must guarantee}

Choose the precision of a transfer and the size of the reserve together.
We use the parameters
\begin{equation}\label{eq:buffer-parameters}
 B=\lceil 100QS/e\rceil,\qquad
 \beta=\frac{1}{200QB},\qquad T_0=\frac1\beta,\qquad
 C_0=1+8QS,\qquad C=2C_0 .
\end{equation}
In particular, \(\beta\ell\ge1\), and \(u\le \ell+2\le2\ell\).
A candidate for the reserve class is \(J_1\) or any large class
satisfying
\begin{equation}\label{eq:abundance}
                          n_c\ge r\ell/(2Q).
\end{equation}
The algorithm tries all these candidates. They are determined by the
input and the query alone.

\begin{lemma}[Common reserve]\label{lem:reserve}
If the interval \([\ell,u]\) is feasible, some candidate \(J_c\)
admits a slot assignment with pool work in
\([\ell\Sigma,u\Sigma]\) such that every slow row \(i\) satisfies
\begin{align}
  \ell s_i-e\le W_i\le u s_i+e,\qquad &W_{ic}\ge\beta\ell ,
                                                  \label{eq:stock}\\
             |W_{ic}-\mu_c x_{ic}|&\le C \quad\text{if }c\ge2.
                                                  \label{eq:mean}
\end{align}
\end{lemma}

The proof has two steps. We first redistribute jobs within one class
while preserving each row's work exactly. This gives a bound on the
discrepancy on rows where the class is already present. We then
trade between classes to supply the rows that lack a sufficient reserve.
The proof is existential. The cone algorithm will find rows satisfying
these conditions without being given either redistribution.

\subsection{A quota preserving exact work}

\begin{lemma}[Common divisor]\label{lem:quota}
Consider the part of a slot assignment in one large class, with sizes
in \([a,b]\subset(0,1]\). Let \(L_i\) be the work of that class in
row \(i\). Preserving the \(L_i\)'s and every type total, one can
redistribute this class fractionally so that the new integral counts
\(c_i\) satisfy, for a single \(\lambda\in[a,b]\),
\[
 c_i\in\{\lfloor L_i/\lambda\rfloor,\lceil L_i/\lambda\rceil\},
                  \qquad |L_i-\lambda c_i|\le\lambda .
\]
\end{lemma}
\begin{proof}
Ignore zero-work rows, whose counts must be zero. If no rows remain,
any \(\lambda\) suffices. For each attainable integral count vector
with the prescribed works and type totals, sort the row means
\(L_i/c_i\) in nonincreasing order. Choose a vector whose sorted list
is lexicographically smallest. This minimum exists because the total
number of slots is fixed.

We claim that
\begin{equation}\label{eq:quota-sep}
          \max_i\frac{L_i}{c_i+1}
                 < \min_{j:c_j\ge2}\frac{L_j}{c_j-1},
\end{equation}
where the minimum of an empty set is \(+\infty\). Otherwise there
are distinct rows \(i,j\) whose means \(v=L_i/c_i\) and \(w=L_j/c_j\)
satisfy
\[
                 v>\frac{L_i}{c_i+1}\ge\frac{L_j}{c_j-1}>w .
\]
An equal-work exchange moves more slots towards the row with the
larger mean. In fact, exchange exactly \(z=vw/(v-w)\) work, sending
a proportional fraction of each row's class vector to the other.
The displayed inequalities give \(c_i(v-w)>w\) and \(c_j(v-w)>v\),
so \(0<z<\min\{L_i,L_j\}\). The net count increase at \(i\) is
\(z/w-z/v=1\), and \(j\) loses one slot. The exchange preserves the work on both rows and all type totals. Both new means are strictly below \(v\), a
lexicographic improvement. This proves~\eqref{eq:quota-sep}.

The left endpoint in~\eqref{eq:quota-sep} is below \(b\) and the
right one is above \(a\). Choose \(\lambda\in[a,b]\) strictly between
them. Then \(c_i-1<L_i/\lambda<c_i+1\) on every positive row,
as desired.
\end{proof}

\subsection{Exchanging work between classes}

\begin{proof}[Proof of Lemma~\ref{lem:reserve}]
Aggregate the fast machines of a feasible schedule. The total slow
work is at least \((r-1)\ell\ge r\ell/2\), so some class \(J_c\)
has at least \(r\ell/(2Q)\) work on slow machines. Fix such a class.
Since no job exceeds one, it is among the candidates.

\paragraph{Controlling the mean of a large class.}
If \(c\ge2\), apply Lemma~\ref{lem:quota} to this class on \emph{all}
rows, including the pool. Let \(a=(c-1)\alpha\) and \(b=c\alpha\).
Here \(b\le2a\). Summing the quota discrepancies over the \(r\)
rows gives
\[
             |P_c-\lambda n_c|\le r\lambda,\qquad
             |\mu_c-\lambda|\le r\lambda/n_c .
\]
This is why the pool participates in the quota step. It makes the
mean on the left the known mean of the entire input class, even if
the pool holds most of that class. A slow row has work at most
\(2S\ell\) and thus at most \(2S\ell/a\) slots of this class. By
\eqref{eq:abundance},
\begin{equation}\label{eq:res-initial}
 |W_{ic}-\mu_c x_{ic}|
 \le\lambda+\frac{2S\ell}{a}\frac{r\lambda}{n_c}
 \le 1+8QS=C_0 .
\end{equation}
For \(c=1\) we skip this step. In both cases each row has the same
work from each class as before. We leave the pool unchanged from now on.

\paragraph{Enough donors.}
Write \(V_j=W_{jc}\) for the current stock on slow row \(j\). A donor
is a slow row with \(V_j\ge\ell/(4Q)\). All other slow rows are
recipients. The donors hold at least \(r\ell/(4Q)\) stock in total.
Set
\[
           v=2B\beta\ell=\frac{\ell}{100Q},
           \qquad h_j=\left\lfloor\frac{V_j}{4v}\right\rfloor
                \quad\text{for each donor }j .
\]
We assign every recipient to one donor and allow donor \(j\) to serve
at most \(h_j\) recipients. This is possible since \(V_j/(4v)\ge
25/4>2\) and
\[
       \sum_{j\text{ donor}} h_j
       \ge\sum_{j\text{ donor}}\frac{V_j}{8v}
       \ge\frac{100r}{32}>r .
\]
Each exchange will send between \(\beta\ell\) and \(v\) work from
the donor. Even a donor used to capacity sends at most \(V_j/4\).

\paragraph{A single exchange.}
A recipient has total work at least \(\ell\) and less than
\(\ell/(4Q)\) in \(J_c\). Some other class therefore contributes
at least \(\ell/(2Q)\) work. Use it as the return class.
All transfers take proportional fractions of the class vectors held
\emph{before} this round of exchanges. Sending \(h\) slots from a
vector of count \(x\) means sending the fraction \(h/x\) of each
type in that vector.

First suppose both classes are large. Write \(a'\) for the donor's
mean size in the reserve class and \(b'\) for the recipient's mean
in the return class. We need integer numbers of slots in both
directions. Put \(N'=\lceil\beta\ell/a'\rceil\). Among the \(B+1\)
fractional parts of \(jN'a'/b'\), \(0\le j\le B\), two lie in the same
one of \(B\) equal subintervals of \([0,1)\). Subtracting gives
integers \(1\le h\le B\) and \(p\) satisfying
\[
                    |hN'a'-pb'|\le b'/B\le 1/B .
\]
Here \(p\ge1\) since \(hN'a'\ge\beta\ell\ge1\) and \(B>1\).
Send \(hN'\) reserve slots and return \(p\) slots. The work sent is
between \(\beta\ell\) and \(B(\beta\ell+1)\le v\).
If just one class is large, take the smallest integral number of
slots of that class giving at least \(\beta\ell\) work. Match their
work exactly with a fraction of the small class. This also sends
between \(\beta\ell\) and \(v\) reserve work, with no error.

\paragraph{Verifying the simultaneous exchanges.}
Every recipient sends at most \(v+1/B\le 2v<\ell/(2Q)\) work,
and every donor keeps at least \(3V_j/4>\beta\ell\). Thus the original
stocks suffice. Every type total is unchanged, and each change of a
large-class count is integral. A recipient incurs work error at most
\(1/B\le e\). On a donor the accumulated error is at most
\[
          \frac{h_j}{B}\le\frac{2S\ell}{4vB}
                     =\frac{50QS}{B}\le e/2 .
\]
Finally, for a large reserve class, the signed discrepancy
\(W_{ic}-\mu_c x_{ic}\) is linear in the class vector. A donor
keeps a fraction of its original vector, and a recipient adds a
fraction of just one donor's original vector to its own. By
\eqref{eq:res-initial}, each resulting discrepancy has magnitude at
most \(2C_0=C\). This proves both~\eqref{eq:stock} and~\eqref{eq:mean}.
\end{proof}

\section{Grouping speeds and restoring machines}\label{sec:restore}

We now construct a slot assignment for \(\ell\ge T_0\). The preceding
section certifies that a common reserve exists. Its use is to correct
the error made by replacing a machine's speed with a convex combination
of nearby speeds. There are two parts to this error. A large change
of the target work can be handled by transferring many slots. Even a
small remaining fraction of a slot, however, can be larger than the
allowed error. We use an integer coordinate to separate these parts.

\subsection{A quotient for each row}

Fix a candidate \(J_c\). For a large candidate write \(\mu=\mu_c\)
and associate with each slow machine its work target at the average
time, together with quotient and residue
\begin{equation}\label{eq:qr}
  b_i=A s_i,\qquad q_i=\lfloor b_i/\mu\rfloor,\qquad
  \rho_i=b_i-\mu q_i\in[0,\mu).
\end{equation}
For the residue and speed bins, respectively, use widths
\begin{equation}\label{eq:bins}
                \eta=\frac{e}{200(C+1)},\qquad \sigma=\frac{\beta\eta}{2}.
\end{equation}
Group the slow machines according to the pair
\[
          \bigl(\lfloor s_i/\sigma\rfloor,
                \lfloor\rho_i/\eta\rfloor\bigr).
\]
For \(c=1\) we group only by the first coordinate and omit the quotient
and residue throughout. A fractional amount of small work can be
transferred exactly. For a large class, the quotients in a single group
can differ by an arbitrarily large integer.

\begin{example}[Two machines]\label{ex:quotients}
Suppose every job in the reserve class has size \(1/2\), and the work
targets of two machines are \(M+1/4\) and \(M+5/4\) for a large
integer \(M\). Take the first speed to be one and the second to be
\((M+5/4)/(M+1/4)\). With the jobs in the table below the average
time is \(M+1/4\). For large enough \(M\) the speeds lie in the same
speed bin, and both residues are \(1/4\). The quotients are \(2M\)
and \(2M+2\). Two rows that each use half of each machine label have
integral quotient \(2M+1\) and target \(M+3/4\).
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
& First row & Second row\\
\midrule
Reserve slots before correction & \(2M-1\) & \(2M-1\)\\
Other work (sizes \(1\) and \(1/4\)) & \(5/4\) & \(5/4\)\\
Reserve slots after correction & \(2M-2\) & \(2M\)\\
Work after correction & \(M+1/4\) & \(M+5/4\)\\
\bottomrule
\end{tabular}
\end{center}
Moving a single slot from the first row to the second restores both
targets. If the two original quotients differed by one, mixing both
labels equally would require half a slot. The integrality condition
below excludes precisely such a fractional quotient.
\end{example}

\subsection{The formulation with fractional machine labels}

Each occupied group \(G\subseteq\slow\) gives one generator type with
prescribed count \(|G|\). In addition to the slot coordinates of
Section~\ref{sec:slots}, a generator has continuous label coordinates
\(y_i\) for the slow machines. They satisfy
\[
  y_i\ge0,\qquad y_i=0\ \ (i\notin G),\qquad \sum_{i\in G}y_i=1 .
\]
Write \(\bar s=\sum_{i\in G}s_i y_i\) for the speed represented by this
row. Impose
\begin{align}
  \ell\bar s-e\le W(z)\le u\bar s+e,\quad &W_c(z)\ge\beta\ell ,
                                                     \label{eq:mixed-work}\\
  |W_c(z)-\mu x_c(z)|\le C,\quad
  &q'=\sum_{i\in G}q_i y_i,\qquad q'\in\mathbb Z .
                                                     \label{eq:mixed-quot}
\end{align}
Line~\eqref{eq:mixed-quot} is imposed only for a large reserve class.
The \(q_i\)'s and \(\mu\) are input constants. In particular,
\(\lambda\) from the quota lemma does not occur in the formulation.
The pool has its original constraints and zero label and quotient fields.
In addition to the global type totals for the jobs, require the sum of
each label coordinate \(y_i\) over all generators to be one.

These are bounded rational polytopes. The bounds on \(z_t\) also bound
the slot counts, and \(q'\) lies between the smallest and largest
quotients of its group. All constraints are linear, including those
involving the speed, because \(\ell,u\) are fixed in the query. There
are at most \(Q\) integer coordinates per generator. For each feasible
interval, Lemma~\ref{lem:reserve} gives at least one candidate with a
solution of this formulation. Indeed, take the slot assignment in the
lemma and set \(y_i=1\) on the row of machine \(i\). For a large
class this sets \(q'=q_i\), an integer. Thus, if every trial is
infeasible, the algorithm may certify infeasibility.

When a trial succeeds, expand the generator multiplicities returned by
Theorem~\ref{thm:cone} into the \(r\) rows. Within each group the matrix
of label coordinates has all row and column sums equal to one. The rows
can mix labels, and the bound \(|s_i-\bar s|\le\sigma\) alone would
allow a work error as large as \(u\sigma\). We next give a constructive
correction whose error is independent of \(u\).

\subsection{Ordering the transfers}

We use the two-dimensional case of the Steinitz lemma with the
dimension bound of Grinberg and Sevast'yanov~\cite{GS}. We include a
construction to make explicit the time required for rational data.

\begin{lemma}[Steinitz ordering]\label{lem:steinitz}
Given rational vectors in \([-1,1]^2\) with sum zero, one can order
them in polynomial time so that every prefix sum lies in \([-2,2]^2\).
\end{lemma}
\begin{proof}
Construct the order backwards. On a remaining set \(U\) of \(h\ge2\)
vectors \(v_j\), maintain coefficients \(\xi_j\in[0,1]\) with
\(\sum_{j\in U}\xi_jv_j=0\) and \(\sum_{j\in U}\xi_j=h-2\).
Uniform coefficients suffice initially. This invariant bounds the sum
of the remaining vectors in the maximum norm by
\(\sum_{j\in U}(1-\xi_j)=2\).

If \(h>2\), take an extreme point of
\[
   \sum_{j\in U}\xi'_jv_j=0,\qquad
   \sum_{j\in U}\xi'_j=h-3,\qquad 0\le \xi'_j\le1 .
\]
Scaling the maintained coefficients shows feasibility. At most three
coordinates are fractional because there are only three equality
constraints besides the box. If none were zero, the coefficient sum
would exceed \(h-3\). Place a vector with coefficient zero last among
the remaining vectors and remove it. The other coefficients maintain
the invariant. The last two or fewer vectors can be ordered arbitrarily.
The sets remaining during this process are prefixes in the final order.
Extreme points can be found by rational linear programming, for example
by successively minimizing coordinates on the optimal face. Each system
uses the original vectors and an integer right-hand side of polynomial
length.
\end{proof}

\begin{lemma}[Restoring the individual machines]\label{lem:restore}
From any feasible collection returned for a trial, one can obtain a slot
assignment in polynomial time in the size of the expanded certificate,
with the pool unchanged and every slow machine satisfying
\begin{equation}\label{eq:restored}
                       \ell s_i-3e\le W_i\le u s_i+3e .
\end{equation}
\end{lemma}
\begin{proof}
Fix a group \(G\) and any bijection \(\pi\) from its rows to the
machines of \(G\). For row \(g\) with represented speed \(\bar s_g\),
the change in its target at time \(A\) is
\[
                   \delta_g=A(s_{\pi(g)}-\bar s_g).
\]
Its magnitude is at most \(A\sigma\). For a large reserve class,
write the difference using~\eqref{eq:qr} and~\eqref{eq:mixed-quot} as
\begin{equation}\label{eq:delta}
 \delta_g=\mu a_g+b'_g,\qquad
 a_g=q_{\pi(g)}-q'_g\in\mathbb Z,\qquad
 b'_g=\rho_{\pi(g)}-\sum_{i\in G}\rho_i y_{gi}.
\end{equation}
The residues belong to the same bin, so \(|b'_g|\le\eta\).
The label margins and the bijection imply that the \(\delta_g\)'s,
\(a_g\)'s and \(b'_g\)'s each sum to zero. For a small reserve class
we need only the \(\delta_g\)'s and set \(b'_g=0\).

Apply Lemma~\ref{lem:steinitz} to
\((\delta_g/(A\sigma),b'_g/\eta)\) and index the rows in this order
by \(1,\ldots,t\). Here \(A\ge\ell\ge T_0>0\). Define prefix sums
\(F_j=\sum_{g\le j}\delta_g\) and \(E_j=\sum_{g\le j}b'_g\).
For a large class put \(H_j=\sum_{g\le j}a_g\), so that
\(F_j=\mu H_j+E_j\). As \(A\le2\ell\),
\begin{equation}\label{eq:prefix}
   |F_j|\le 2A\sigma\le 2\eta\beta\ell,\qquad |E_j|\le2\eta .
\end{equation}

\paragraph{Why prefixes suffice.}
Across the edge between \(j\) and \(j+1\), send a signed amount \(F_j\)
of work from \(j+1\) to \(j\), reversing the direction if it is negative.
The net gain at row \(j\) would be \(F_j-F_{j-1}=\delta_j\), since
\(F_0=F_t=0\). Figure~\ref{fig:transfers} illustrates the cancellation.
For a small reserve class send these amounts exactly
from the original small-class vectors. By~\eqref{eq:prefix}, even two
outgoing edges together require at most \(4\eta\beta\ell<\beta\ell\)
work. This is available by~\eqref{eq:mixed-work}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=3cm,y=1cm,
  row/.style={draw=ink,rounded corners=2pt,fill=ink!4,minimum width=14mm,
              minimum height=7mm,text=ink,font=\small},
  transfer/.style={-{Stealth[length=2.2mm]},draw=accent,line width=.9pt},
  amount/.style={above=2pt,text=accent,font=\small}]
  \foreach \i/\gain in {1/{+2},2/{-3},3/{+2},4/{-1}}{
    \node[row] (r\i) at (\i,0) {Row \i};
    \node[below=4pt,font=\small] at (r\i.south) {\(\delta_{\i}=\gain\)};
  }
  \draw[transfer] (r2.west) -- node[amount] {\(2\)} (r1.east);
  \draw[transfer] (r2.east) -- node[amount] {\(1\)} (r3.west);
  \draw[transfer] (r4.west) -- node[amount] {\(1\)} (r3.east);
\end{tikzpicture}
\caption{Ideal transfers in work units. The signed prefix sums are
\(2,-1,1,0\). Row 2 sends work to both neighbors, while row 3
receives work from both. Regardless of the group size, each row
participates in at most two transfers.}
\label{fig:transfers}
\end{figure}

\paragraph{Sending integral numbers of slots.}
For a large reserve class use the same direction convention with the
signed \emph{number of slots} \(H_j\). If it is nonzero, the donor,
say row \(g\), sends the fraction \(|H_j|/x_{gc}\) of its original
reserve vector. To bound this fraction observe that
\[
   |\mu H_j|\le |F_j|+|E_j|\le 4\eta\beta\ell,\qquad
   \mu x_{gc}\ge \tfrac12 W_{gc}\ge \tfrac12\beta\ell .
\]
Here \(\beta\ell\ge1\), and the largest and smallest sizes in a large
class differ by a factor at most two. The fraction is therefore at
most \(8\eta\) and the two
possible outgoing transfers use at most \(16\eta<1\) of the original
vector. All transfers can be made simultaneously. They preserve
every type total, nonnegativity and integral large-class counts.

The signed work sent differs from \(F_j\) by at most
\[
      |E_j|+\frac{|H_j|}{x_{gc}}|W_{gc}-\mu x_{gc}|
                          \le 2\eta+8\eta C .
\]
When \(H_j=0\) the first term alone suffices. The two incident errors
at a row sum in magnitude to at most \(4\eta+16\eta C\le e\).
Thus the actual gain differs from \(\delta_g\) by at most \(e\).

\paragraph{Both endpoints.}
For \(i=\pi(g)\) and either endpoint \(v\in\{\ell,u\}\),
\[
         v\bar s_g+\delta_g=v s_i+(A-v)(s_i-\bar s_g).
\]
The last term has magnitude at most \(2\sigma\le e\). The slack \(e\)
in~\eqref{eq:mixed-work}, the transfer error \(e\), and this endpoint
error give~\eqref{eq:restored}. The construction uses only the ordering
algorithm and rational operations on the original rows and their sums.
\end{proof}

The choice to correct the target at time \(A\) is useful here. A single
correction translates both ends of a short time interval accurately,
even when the two work targets themselves are large. The second
coordinate of the Steinitz ordering keeps fractional remainders from
accumulating over the path.

\section{Rounding and running time}\label{sec:round}

\subsection{Rounding a compact assignment}

It remains to put whole jobs in the slots. We use the following
rounding theorem for an explicit list of jobs. For classes
\(((c-1)\alpha p_{\max},c\alpha p_{\max}]\) with \(1/\alpha\) integral,
suppose individual jobs are fractionally assigned, each row has an
integral count in every class, and the fractional works lie in given
row intervals. The algorithm of Buchem, Rohwedder, Vredeveld, and
Wiese~\cite[full version, Lemma~11]{BRVW} produces a whole-job
assignment in polynomial time, violating either endpoint by at most
\(\alpha p_{\max}\). The number of distinct intervals is unrestricted
in this rounding step, as also stated in~\cite[Lemma~22]{JOS}.

We must account for two differences. Our small class can have fractional
row counts and the input may encode exponentially many jobs.

\begin{lemma}[Compressed rounding]\label{lem:round}
A slot assignment in the normalized instance can be rounded to a
schedule on its rows, changing the work of each row by at most
\(2\alpha\). The running time is polynomial in the binary description
of the assignment and the input.
\end{lemma}
\begin{proof}
Let \(f_i\) be the small-class count on row \(i\). The sum of the
\(f_i\)'s is an integer. Pad each such count to \(\lceil f_i\rceil\)
using fractional parts of
\[
           Z=\sum_i(\lceil f_i\rceil-f_i)
\]
artificial jobs of size \(\zeta=\alpha/(Z+1)\). Here \(Z\) is a
nonnegative integer smaller than the number of rows. These jobs
belong to the small class and have total work \(Z\zeta<\alpha\).
All class counts on all rows are now integral.

Freeze \(\lfloor z_{it}\rfloor\) real jobs of type \(t\) on row \(i\).
The residual multiplicity of each type is an integer strictly smaller
than the number of rows, since it is a sum of fractional parts.
If no job of size one remains, unfreeze one such job on a row where
one was frozen. This keeps all residual class counts integral and
ensures that the largest residual job still has size one, so the
rounding theorem uses exactly the original classes. There are now at
most \(r\) residual jobs per type and at most \(O(r(d+1))\) jobs
including padding.

Expand only the residual jobs. If \(a'_t>0\) copies of a type remain
with residual masses \(z'_{it}\), give each copy fraction
\(z'_{it}/a'_t\) on row \(i\), and similarly for the artificial jobs.
Use each row's current fractional residual work as both endpoints of
its interval. The cited rounding theorem changes that work by at
most \(\alpha\). Restore the frozen counts and discard all artificial
jobs. The fractional and integral artificial work of any row both
lie in \([0,Z\zeta]\), so their difference contributes less than
\(\alpha\) to the error. All real type counts are preserved globally.
The resulting schedule is recorded by adding the rounded counts to
the binary frozen counts.
\end{proof}

\subsection{Completing the interval algorithm}

\begin{proof}[Proof of Proposition~\ref{prop:oracle}]
The algorithm for a fixed interval is as follows.
\begin{enumerate}
\item Form the pool and the size classes. If \(\ell<T_0\), solve the
  rounded endpoint formulation of Section~\ref{sec:low}. Otherwise
  try the candidates of Section~\ref{sec:reserve} with the formulation
  of Section~\ref{sec:restore}. If no formulation succeeds, report
  infeasibility.
\item Take any successful certificate. In the first case assign the
  rows to the machines within each type. In the second case apply
  Lemma~\ref{lem:restore}. This yields a slot assignment with exact
  pool interval and slow-row work error at most \(3e\).
\item Drop the empty pool if \(\Sigma=0\). Round by
  Lemma~\ref{lem:round} and distribute any nonempty pool by
  Lemma~\ref{lem:pool}. Return the resulting counts.
\end{enumerate}

For a feasible interval the first step succeeds, by outward rounding
or by the common reserve lemma and the choice of a single label per row.
Every successful certificate gives a schedule. On slow machines,
dividing the absolute work error \(3e+2\alpha\) by \(s_i\ge1\)
gives time error at most \(\Delta\). The pool has absolute work error
at most \(2\alpha\), giving time error at most \(\alpha\) on each fast
machine. This also covers a pool with positive total speed and no jobs,
for which all prefix cuts coincide.

\paragraph{Number of types.}
By~\eqref{eq:accuracy} and~\eqref{eq:buffer-parameters},
\(S=2Q\), \(B=O(Q^4)\), \(T_0=\beta^{-1}=O(Q^5)\),
and \(C=O(Q^2)\). The small-target formulation therefore has
\(Q^{O(1)}\) types. With a large target,
\(\eta^{-1}=O(Q^4)\) and \(\sigma^{-1}=O(Q^9)\). Since
\(s_i<S\) for slow machines and \(0\le \rho_i<\mu\le1\), the number
of types including the pool is bounded by
\[
        1+(1+\lceil S/\sigma\rceil)(1+\lceil 1/\eta\rceil)
                           =O(Q^{14}).
\]
The bound also applies when the residue is omitted. There are
at most \(Q\) trials, each with at most \(Q\) integral coordinates
per generator.

\paragraph{Encoding and construction time.}
All the quantities defining a formulation can be computed by exact
rational arithmetic. In particular, sums of the input rationals have
denominators dividing the product of their denominators. The bit
length of this product is bounded by the sum of their bit lengths.
The counts, means, endpoints, and the floors in~\eqref{eq:qr} and in
the grouping rule thus have polynomial encoding length in the input
and \(\log Q\). We form only occupied groups. Even with one label
coordinate per slow machine in each type, the description length is
at most \(Q^{O(1)}\size^{O(1)}\). Substituting these parameters in
\eqref{eq:cone} bounds the total time for the cone calls by
\[
       2^{\,Q^{O(1)}2^{O(Q)}}\size^{O(1)}
                   = 2^{\,2^{O(Q)}}\size^{O(1)} .
\]

Returned multiplicities describe just \(r\le m+1\) generators in
total. Their expansion is polynomial in the explicit machine list
and the certificate length. In the reconstruction, all transfers
use fractions of the original vectors. Each new coordinate is a sum
of its retained part and at most two incoming parts. Prefix sums and
these rational operations have polynomial bit length in the expanded
certificate. The same holds for the linear programs of
Lemma~\ref{lem:steinitz}, the residual rounding instance and the
prefix cuts. Polynomial work in the certificate length preserves the
stated time bound. Only the \(O(r(d+1))\) residual jobs need to be
expanded. The algorithm never computes a balancing or reserve-building
sequence for an unknown feasible schedule.
\end{proof}

\section{Concluding questions}\label{sec:conclusion}

The covering reduction uses speed differences to preserve information
over many numerical scales. Its binary encoding is essential to the
size analysis. Does the exclusion of an EPTAS still hold when all
job sizes and machine speeds are polynomially bounded integers?

The additive algorithm eliminates the dependence on the number of distinct speeds by pooling fast machines and grouping slow machines according to their speeds and, when necessary, the residues of their work targets.
Both steps exploit the common additive allowance \(\varepsilon p_{\max}/s_{\min}\).
For covering and makespan, can one achieve the finer allowance \(\eps p_{\max}/s_i\) on every machine
\(i\) with parameter \(1/\eps\) alone? Such a result would have to
control the work error even at the highest speeds.

Finally, the doubly exponential term comes from solving the mixed
integer-cone problem with one integer count for each large class and
at most one additional quotient. Can the specific interval and slot
constraints in this formulation be exploited to obtain a singly
exponential dependence on a polynomial in \(1/\eps\)?

\section*{AI Disclosure}
The authors used ChatGPT Astra to obtain the results and to draft the paper.

\clearpage
\begingroup
\small
\raggedright
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainurl}
\bibliography{references}
\endgroup
\end{document}